\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,graphicx,xcolor}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Gauss's 'Most Important Theorem' of 1840 Is False},pdfauthor={C. M. Hong},pdfkeywords={Carl Friedrich Gauss, Potential theory, Newtonian potential, Single-layer potentials, Signed measures, Total variation, Equilibrium measures, Dirichlet energy, History of mathematics, Lean 4},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\R}{\mathbb R}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\sphere}{S^2}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\av}[1]{\overline{#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ds}{\dd\sigma}

\title[Gauss's \lq{}Most Important Theorem' of 1840 Is False]{Gauss's \lq{}Most Important Theorem'\\ of 1840 Is False}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026\quad\textsc{doi}\enspace \href{https://doi.org/10.5281/zenodo.25699505}{10.5281/zenodo.25699505}}
\begin{document}
\begin{abstract}
Gauss himself called his surface representation theorem ``the most important theorem of our whole investigation'' in his 1840 memoir on potential theory. He asserted that a signed surface density could reproduce any continuous boundary value up to a constant. On the unit sphere we give a counterexample even for finite signed measures and almost-everywhere equality. The function is differentiable everywhere, analytic off one point and belongs to $H^s$ for every $s<1$. With probability area $\sigma$, the least total variation needed for $L^1$ error at most $\delta$ is asymptotic to $\tfrac{4\sqrt2}{9\pi}(\log(1/\delta))^{9/2}$. For the probability measures minimizing Gauss's perturbed energy we prove $\|(\mu_\eps-\sigma)/\eps\|_{\TV}\asymp\eps^{-9/11}$.
\end{abstract}
\maketitle

\section{The assertion and the counterexample}
In art.~31 of his memoir Gauss \cite[p.~41]{G} allows an arbitrary finite, continuously varying function $U$. In art.~33 he prescribes the total mass of a surface distribution of either sign and requires its potential to differ from $U$ by a constant. On p.~44 he writes ``jenes wichtigsten Satzes unserer ganzen Untersuchung''. In art.~34 he allows the mass to vary so that one may prescribe the constant.

There are two distinct issues in the proof. The first is the existence of a minimizer among positive charges. The second is the passage from positive to signed mass. On p.~45 Gauss takes ``the limiting value of $(m'-m^0)/\eps$ as $\eps$ decreases indefinitely'' (our translation), then concludes that the potential differs from $U$ by a constant. We give the minimization step its full force by admitting all probability measures. The resulting quotients have unbounded total variation. This rules out a weak-star limit among finite measures without presuming that Gauss specified a topology. Even a different construction cannot produce a finite signed measure for our datum.

We ask how much charge is needed to approximate a datum of finite Dirichlet energy and how fast Gauss's quotients diverge.

Let $\sigma$ be probability area on $\sphere\subset\R^3$, and $n=(0,0,1)$. Write
\[
 S\mu(x)=\int |x-y|^{-1}\,\dd\mu(y),\qquad
 I(\mu)=\int S\mu\,\dd\mu .
\]
For fixed $x$, the chord distance $r=|x-y|$ has law $r\,\dd r/2$ on $[0,2]$. Thus $S\sigma=1$ and $S\mu\in L^1(\sigma)$ for every finite signed Borel measure. We use energy for positive measures and for signed measures with $I(|\mu|)<\infty$. All function norms use $\sigma$, and $\|\mu\|_{\TV}=|\mu|(\sphere)$.

For $x=(x_1,x_2,z)\ne n$ and fixed $a\ge0$, set
\[
 u=(1-z)^{-1},\quad \phi=e^u,\quad U_a(x)=u^a e^{-u}\sin\phi,\quad U_a(n)=0.
\]
Write $U=U_a$, $q=a+1/2$, $p=q+1$. Define
\[
 C_a(\delta)=\inf_{\mu,b}\{\|\mu\|_{\TV}:\ \|S\mu+b-U\|_1\le\delta\},
\]
where $\mu$ ranges over finite signed measures and $b\in\R$ is free.

\begin{theorem}\label{approx}
As $\delta\downarrow0$,
\[
 C_a(\delta)\sim\frac{2\sqrt2}{\pi q}\bigl(\log(1/\delta)\bigr)^q .
\]
In particular, $S\mu+b=U_a$ is impossible even $\sigma$-almost everywhere.
\end{theorem}
\begin{theorem}\label{equil}
For $\eps>0$ let $\mu_\eps$ minimize $I(\mu)-2\eps\int U_a\,\dd\mu$ over probability measures on $\sphere$. Minimizers exist and every choice satisfies
\[
 \left\|\frac{\mu_\eps-\sigma}{\eps}\right\|_{\TV}
 \asymp \eps^{-q/p}\qquad(\eps\downarrow0).
\]
No sequence with $\eps\downarrow0$ has a weak-star convergent subsequence of these quotients in the space of finite measures.
\end{theorem}
Here $\sim$ means ratio tending to one and $\asymp$ denotes two positive constant bounds on the ratio. For the example in the abstract, $U_4=u^4 e^{-u}\sin(e^u)$, the two laws are
\[
 C_4(\delta)\sim\frac{4\sqrt2}{9\pi}\bigl(\log(1/\delta)\bigr)^{9/2},\qquad
 \left\|(\mu_\eps-\sigma)/\eps\right\|_{\TV}\asymp\eps^{-9/11}.
\]
The exponent $9/2$ comes from integrating the absolute value of the inverse density over many oscillations. Positivity introduces a second scale. The density of a perturbation of size $\eps$ first becomes comparable in amplitude to the background density when $\eps u^{11/2}$ is of order one.

\section{Inverting a truncated oscillation}
Let $P_t$ be the Poisson operator on the sphere at radius $0<t<1$, with kernel $(1-t^2)/|tx-y|^3$. On smooth functions define $A$ by the multiplier $2\ell+1$ on spherical harmonics of degree $\ell$. The generating function for Legendre polynomials and the addition theorem give the multipliers $t^\ell/(2\ell+1)$ for $|tx-y|^{-1}$. Since
\[
 |tx-y|^2=(1-t)^2+t|x-y|^2 ,
\]
dominated convergence against any fixed harmonic gives the boundary multipliers also for measure inputs, by Fubini. In particular
\begin{equation}\label{inverse}
 S((Af)\sigma)=f,\quad \int Af\,\ds=\int f\,\ds,\quad
 \int Af\,S\mu\,\ds=\int f\,\dd\mu .
\end{equation}
Here the first equality holds everywhere for smooth $f$ by continuity. We also use
\begin{equation}\label{sing}
 Af(x)=f(x)+4\,\mathrm{p.v.}\!\int\frac{f(x)-f(y)}{|x-y|^3}\,\ds(y).
\end{equation}
Indeed $(f-P_t f)/(1-t)$ has limiting multiplier $\ell$. In the integral for this quotient the linear term of the geodesic Taylor expansion averages to zero on each circle about $x$. The remainder is $O(r^2)$, giving domination as $t\uparrow1$ and yielding \eqref{sing}. Splitting at $0<h\le1$ gives
\begin{equation}\label{bound}
 \|Af\|_\infty\le C\big(h^{-1}\|f\|_\infty+h\|\nabla^2 f\|_\infty\big),
\end{equation}
where derivatives are intrinsic to the sphere.

Fix a smooth $\chi:\R\to[0,1]$ equal to one on $(-\infty,0]$ and zero on $[1,\infty)$. Write $\chi_L=\chi(u-L)$, $F_L=\chi_L U$, extended by zero at $n$.
\begin{lemma}\label{wave}
Uniformly in $L\ge4$ and $x\ne n$,
\begin{equation}\label{point}
 AF_L(x)=2\chi_L u^{a+1}\sqrt{2u-1}\,\sin(e^u)+O_a(1).
\end{equation}
The same bound holds at $n$ with leading term zero.
\end{lemma}
\begin{proof}
Write $B=\chi_L u^a e^{-u}$, $k=\nabla\phi(x)$. In chord coordinates about $x$,
\[
 y=(1-r^2/2)x+r\sqrt{1-r^2/4}\,\omega,\qquad
 \ds(y)=r\,\dd r\,\dd\theta/(4\pi),
\]
where $\omega$ runs over the unit tangent circle with angle $\theta$. We have $|\nabla u|=u\sqrt{2u-1}$. Take $u=u(x)$ large enough that $R=e^{-u/2}<u^{-2}$.

For $r\ge u^{-2}$, both $x$ and $y$ are within $C r^{1/4}$ of $n$, since $|x-n|=\sqrt{2/u}$. The bound $|F_L(y)|\le C_a|y-n|^8$ and its counterpart at $x$ make the numerator in \eqref{sing} $O(r^2)$, contributing $O(1)$. For $r\le u^{-2}$ the shorter arc stays where $u(y)=u+O(1)$, by $|z(y)-z(x)|\le r$. There the values and first two derivatives of $B$ and $\phi$ are bounded respectively by $P(u)e^{-u}$ and $P(u)e^u$, with $P$ a polynomial that may increase from line to line. This follows by the chain rule from $u=(1-z)^{-1}$ and bounded derivatives of $\chi$. Thus $R\le r\le u^{-2}$ costs at most $C P(u)e^{-u}/R$.

For $r<R$, Taylor expansion along the arc of length $r+O(r^3)$ gives
\[
 F_L(y)= B(x)\sin(\phi(x)+r k\cdot\omega)
  +r(\nabla B(x)\cdot\omega)\sin\phi(x)+O(P(u)r^2).
\]
Indeed the phase remainder $O(P(u)e^u r^2)$ is multiplied by $B(x)$, and the linear amplitude term times the change of sine is $O(P(u)e^{-u}r\,P(u)e^u r)$. The displayed linear term averages to zero. The integrated error is $O(P(u)R)$. Extending the remaining plane wave difference to all tangent radii costs $O(P(u)e^{-u}/R)$. Its odd part cancels, and
\[
 \frac1\pi\int_{\R^2}\frac{1-\cos(k\cdot w)}{|w|^3}\,\dd w=2|k|.
\]
To see this, integrate transverse to $k$ to obtain $2/s^2$ at longitudinal coordinate $s$, then use $\int_\R(1-\cos s)s^{-2}\,\dd s=\pi$. Thus the leading term is $2|k|B(x)\sin\phi(x)$, as claimed. The separate term $F_L(x)$ is bounded. For bounded $u$ use uniform second derivative bounds in a fixed neighborhood away from $n$ and boundedness elsewhere. At $n$ use the eighth-power bound directly.
\end{proof}

\section{The exact cost of approximation}
For a periodic function $h$ of period $2\pi$ write $\av h$ for its mean. Under $\sigma$, $u$ has law $\dd u/(2u^2)$ on $[1/2,\infty)$. The weight in \eqref{point} after integration is $W(u)=u^{a-1}\sqrt{2u-1}\sim\sqrt2\,u^{q-1}$. For continuous periodic $h$,
\begin{equation}\label{av}
 \int_1^L W(u)h(e^u)\,\dd u
 =\frac{\sqrt2}{q}\av h\,L^q+o(L^q).
\end{equation}
Indeed $h-\av h$ has a bounded primitive. Integration by parts against $W(u)e^{-u}$ gives bounded error since its derivative is integrable. A transition interval $[L,L+1]$ costs $O(L^{q-1})$. Taking $h=|\sin|$ in \eqref{av} and using Lemma~\ref{wave} gives
\begin{equation}\label{sizes}
 \|AF_L\|_1\sim K_a L^q,\quad K_a=\frac{2\sqrt2}{\pi q},\quad
 \|AF_L\|_\infty=O(L^p),\quad
 \|U-F_L\|_\infty=O(L^a e^{-L}).
\end{equation}

For a fixed smooth $2\pi$-periodic $H$ with $|H|\le1$, put
\[
 g_L=(1-\chi_{\sqrt L})\chi_L H(e^u),\qquad
 g_L^0=g_L-\int g_L\,\ds .
\]
The lower cutoff confines the test to area at most $1/(2\sqrt L)$, so $\|g_L^0\|_\infty\le1+o(1)$. Since $|\nabla u|\le C u^{3/2}$ and $|\nabla^2u|\le C u^3$, the Hessian of $g_L$ is $O_H(e^{2L}L^3)$. In \eqref{bound} use $h=e^{-L}L^{-3/2}$ to get
\begin{equation}\label{g}
 \|Ag_L\|_\infty+\|Ag_L^0\|_\infty=O_H(e^L L^{3/2}).
\end{equation}
By \eqref{point} and \eqref{av},
\begin{equation}\label{pair}
 \int g_L^0 AF_{2L}\,\ds
 =\frac{\sqrt2}{q}\,\av{H\sin}\, L^q+o(L^q).
\end{equation}
Indeed, deleting $u\le\sqrt L+1$ costs $O(L^{q/2})$ and subtracting the mean costs $O(1)$ by \eqref{inverse}. The formula also holds with $g_L$.

\begin{proof}[Proof of Theorem~\ref{approx}]
Put $D=\log(1/\delta)$. For the upper bound take $L=D+(a+2)\log D$ and $\mu=(AF_L)\sigma$. Equations \eqref{inverse} and \eqref{sizes} give error at most $\delta$ for large $D$ and norm asymptotic to $K_aD^q$.

For the lower bound take $L=D-3\log D$. For every admissible pair $(\mu,b)$, the zero mean of $Ag_L^0$ eliminates $b$. By \eqref{inverse} and self-adjointness,
\[
\begin{aligned}
 (1+o(1))\|\mu\|_{\TV}
 &\ge\int g_L^0\,\dd\mu=\int Ag_L^0(S\mu+b)\,\ds\\
 &\ge\int g_L^0 AF_{2L}\,\ds
    -O_H\big(e^L L^{3/2}(\delta+L^a e^{-2L})\big).
\end{aligned}
\]
The last error tends to zero. Divide by $D^q$, take the lower limit using \eqref{pair}, then take $H(t)=\tanh(j\sin t)$ with $j\to\infty$. Dominated convergence gives $\av{H\sin}\to2/\pi$, proving the matching constant. An exact representation would bound $C_a(\delta)$ for all $\delta>0$.
\end{proof}

\section{The positive minimizers}
The energy is lower semicontinuous under weak convergence of probabilities, by truncating the kernel at increasing finite levels. Compactness gives a minimizer $\mu=\mu_\eps$, of finite energy by comparison with $\sigma$. For signed $\nu$ with $I(|\nu|)<\infty$ the diagonal is $|\nu|\times|\nu|$-null. The formula
\[
 d^{-1}=\pi^{-1/2}\int_0^\infty s^{-1/2}e^{-s d^2}\,\dd s
\]
therefore applies for $d=|x-y|$ almost everywhere in the energy integral. Each Gaussian kernel is positive semidefinite, since $e^{-2s}e^{2s x\cdot y}$ expands in nonnegative multiples of tensor inner products. Absolute integrability permits Fubini, so $I(\nu)\ge0$. In particular $\sigma$ minimizes the unperturbed problem since $S\sigma=1$. Cauchy--Schwarz for the energy of $\nu$ and $(Af)\sigma$ gives, for smooth $f$,
\begin{equation}\label{cs}
 \left|\int f\,\dd\nu\right|^2\le I(\nu)\int fAf\,\ds .
\end{equation}

Put $V=S\mu$ and $\beta=\int(V-\eps U)\,\dd\mu$. Varying $\mu$ toward a probability $\tau$ of finite energy with finite mutual energy gives $\int(V-\eps U)\,\dd\tau\ge\beta$. Take normalized restrictions of $\sigma$ and of $\mu$ to sets of positive respective measure. They meet these conditions by $S\sigma=1$ and $I(\mu)<\infty$. Thus
\begin{equation}\label{var}
 V\ge\beta+\eps U\quad\sigma\text{-a.e.},\qquad
 V=\beta+\eps U\quad\mu\text{-a.e.}
\end{equation}
For the equality use the defining average of $\beta$.

\subhead{A comparison probability}
Take $L=c\eps^{-1/p}$ with a sufficiently small fixed $c>0$ and $\eps$ small. Lower the truncated datum on the last cap by putting
\[
 D_L=\sup_{u\ge L}|U|,\qquad F=F_L-D_L(1-\chi_L).
\]
Then $F\le U$, with equality for $u\le L$, and $\|U-F\|_\infty\le 2D_L=O(L^a e^{-L})$. Equation \eqref{bound} with $h=L^{-3/2}$ gives $\|A(1-\chi_L)\|_\infty=O(L^{3/2})$ by the derivative bounds on $u$. Thus $\|AF-AF_L\|_\infty=o(1)$. Define
\[
 \beta_0=1-\eps\int F\,\ds,\qquad p_0=\beta_0+\eps AF,\qquad
 \rho=p_0\sigma.
\]
By \eqref{sizes}, $1/2\le p_0\le3/2$ for our choice of $c$. Equation \eqref{inverse} gives $\rho(\sphere)=1$ and $S\rho=\beta_0+\eps F$. Integrating \eqref{var} against $\sigma$ gives $\beta\le1-\eps\int U\,\ds\le\beta_0$. Expanding the minimized functional around $\rho$, and using equal masses, gives
\begin{equation}\label{small}
 I(\mu-\rho)\le 2\eps\int(U-F)\,\dd(\mu-\rho)
 \le C\eps L^a e^{-L}.
\end{equation}

\subhead{The lower bound}
Take $g=g_{L/2}$ with $H=\sin$. By \eqref{pair} and $\av{\sin^2}=1/2$,
\[
 \int g\,\dd(\rho-\sigma)=
 \eps\left(\frac{\sqrt2}{2q}(L/2)^q+o(L^q)\right).
\]
Here replacing $AF_L$ by $AF$ costs $o(1)$ inside the parentheses, and the centering constant costs $O(1)$. By \eqref{cs}, \eqref{small} and \eqref{g},
\[
 \left|\int g\,\dd(\mu-\rho)\right|^2
 \le C\eps L^a e^{-L}e^{L/2}L^{3/2}=o(\eps^2 L^{2q}).
\]
Since $|g|\le1$, this proves $\|\mu-\sigma\|_{\TV}\ge c_1\eps L^q$.

\subhead{Control away from the last cap}
Small energy alone does not bound total variation. We prove the measure inequality
\begin{equation}\label{dom}
 \mu|_{E_0}\le\rho|_{E_0},\qquad E_0=\{u\le L\},
\end{equation}
without assuming any density for $\mu$. Put $p_\beta=\beta+\eps AF\le p_0$. By \eqref{var}, $w=S\mu-S(p_\beta\sigma)$ is nonnegative $\sigma$-almost everywhere and vanishes $\mu$-almost everywhere on $E_0$.

For $0<t<1$ the multipliers give $P_t(S\nu)(x)=\int |tx-y|^{-1}\,\dd\nu(y)$. Define $T_t$ with the resulting kernel $K_t$ by
\[
 T_t\nu=\frac{S\nu-\sqrt t\,P_t(S\nu)}{1-\sqrt t},\qquad
 K_t(d)=\frac{d^{-1}-(d^2+(1-t)^2/t)^{-1/2}}{1-\sqrt t}.
\]
The kernel is nonnegative, integrates to one against $\sigma$ and tends uniformly to zero for $d\ge d_0>0$ as $t\uparrow1$, by the mean value theorem. Thus $T_t(f\sigma)\to f$ uniformly for continuous $f$. It also has nonnegative quadratic form on finite-energy charges by the Gaussian argument above, with the extra nonnegative factor $(1-e^{-s(1-t)^2/t})/(1-\sqrt t)$.

Since $P_t w\ge0$, we have $T_t\mu\le T_t(p_\beta\sigma)\le T_t\rho$ at $\mu$-almost every point of $E_0$. For any Borel $E\subset E_0$ let $\nu=\mu|_E$. Positivity of the quadratic form on $\nu-f\sigma$ and pointwise positivity of the kernel imply
\[
 2\int T_t(f\sigma)\,\dd\nu-\int f T_t(f\sigma)\,\ds
 \le\int T_t\nu\,\dd\nu\le\int T_t\rho\,\dd\nu
\]
for every continuous real $f$. Letting $t\uparrow1$ gives
$2\int f\,\dd\nu-\int f^2\,\ds\le\int p_0\,\dd\nu$.
Approximate $p_0\mathbf{1}_E$ by continuous functions in $L^2(\sigma+\nu)$. This yields $\int_E p_0\,\dd\mu\le\int_E p_0^2\,\ds$ for every such $E$. Dividing the measure inequality by $p_0\ge1/2$ proves \eqref{dom}.

\begin{proof}[Completion of the proof of Theorem~\ref{equil}]
Write $C_L=\{u>L\}$, including $n$. Choose a smooth cutoff $\psi$ between zero and one, equal to one on $C_L$ and zero for $u\le L/2$, by scaling a fixed function of $u/L$. Its Hessian is $O(L^2)$, so $\|A\psi\|_\infty=O(L)$ by \eqref{bound}. By \eqref{cs} and \eqref{small},
\[
 \mu(C_L)\le\int\psi\,\dd\rho+O((\eps L^{a+1}e^{-L})^{1/2})
 =O(L^{-1}),
\]
since $\sigma\{u>L/2\}=1/L$. By \eqref{dom} the positive part of $\mu-\rho$ is carried by $C_L$. Equal masses give $\|\mu-\rho\|_{\TV}\le 2\mu(C_L)$. Also $\|\rho-\sigma\|_{\TV}=O(\eps L^q)$ by \eqref{sizes}. Since $L^{-1}\asymp\eps L^q$, the triangle inequality gives the matching upper bound. Divide by $\eps$ and use $L=c\eps^{-1/p}$. Weak-star convergence would imply bounded norms by uniform boundedness.
\end{proof}

\section{Regularity and the scope of the counterexample}
\subhead{The classical energy obstruction}
Suppose a continuous $G$ equals $S\mu+b$ almost everywhere. Put $\lambda=\mu+b\sigma$ and let $G_\ell$ denote the degree-$\ell$ harmonic projection. Testing the uniformly convergent Poisson expansion at $t<1$ against $\lambda$ gives
\[
 \sum_{\ell\ge0}(2\ell+1)t^\ell\|G_\ell\|_2^2
 =\int P_tG\,\dd\lambda\le\|G\|_\infty\|\lambda\|_{\TV}.
\]
Hence $G\in H^{1/2}(\sphere)$. Its harmonic extension has finite Dirichlet energy, since by Green's identity the energy divided by $4\pi$ is $\sum_\ell\ell\|G_\ell\|_2^2$. Continuous data with infinite extension energy, as in \cite{B}, thus already obstruct representation. Cartan \cite[p.~87, n.~13]{K} exhibited incompleteness of signed measures in the energy norm using concentric shells.

\subhead{Where the example lies}
Our datum is real analytic off $n$ and decays faster than every power of $|x-n|$ as $x\to n$. Its derivative at $n$ is zero. Freezing $u$ at $\min(u,L)$ gives a uniform error $O(L^a e^{-L})$ and a Lipschitz bound $O(L^{a+2})$, by differentiating in $z$. Taking $L=\log(1/h)$ gives modulus $O(h\log^{a+2}(1/h))$, hence every H\"older exponent below one. For $0<s<1$, the radial majorant near zero in the fractional Sobolev seminorm with denominator $|x-y|^{2+2s}$ is
\[
 C r^{1-2s}\log^{2a+4}(1/r)\,\dd r ,
\]
which is integrable. Thus the inverse exists in $H^{-1/2}$ by the multipliers, consistently with \cite{NP}, yet Theorem~\ref{approx} excludes all finite measures.

For $G\in H^1$, on the other hand, $f_\ell=(2\ell+1)G_\ell$ defines an $L^2$ density with $S(f\sigma)=G$ almost everywhere and
\[
 \|f\|_2^2=\|G\|_2^2+4\|\nabla G\|_2^2,
\]
since $(2\ell+1)^2=1+4\ell(\ell+1)$. This includes all Lipschitz data. Consequently $U_a\in\bigcap_{s<1}H^s(\sphere)$ and $U_a\notin H^1(\sphere)$.

\subhead{What survives}
The Dirichlet problem requires no finite representing charge. Gauss's applications in art.~36 to actual sources also survive on the sphere. For $|b|<1$ the Poisson formula gives
\[
 |x-b|^{-1}=\int\frac{1-|b|^2}{|b-y|^3}\frac{\ds(y)}{|x-y|},\qquad |x|>1.
\]
For an exterior point $|b|>1$, put $b^*=b/|b|^2$. The boundary values are $|b|^{-1}|x-b^*|^{-1}$. Use the density above for $b^*$ scaled by $|b|^{-1}$. Continuity up to the sphere and interior uniqueness give equality inside. Superposition applies to finite sources separated from the sphere.

\smallskip\noindent{\footnotesize\textbf{Formal verification.} The Lean~4 files in the embedded archive, also available at \href{https://doi.org/10.5281/zenodo.25699505}{Zenodo 10.5281/zenodo.25699505}, check an earlier lower bound of order $(\log(1/\delta))^{5/2}$ and its variational analogue under explicit hypotheses, leaving the sphere instantiation and the sharp estimates of Theorems~\ref{approx} and~\ref{equil} outside the formalization.\par}

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}